\documentclass[a4paper,11pt]{article}
\def\PaperTitle{Leading forms on two Cartesian grids and reconstruction from a single degree}
\def\PaperSubject{Preprint v0.3. DOI 10.5281/zenodo.25689794. 27 December 2026.}
\def\Prove{Proof}
\def\Theorem{Theorem}
\def\Lemma{Lemma}
\usepackage[paper=a4paper,top=23.5mm,bottom=25.5mm,left=26mm,right=26mm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}

\usepackage[unicode=true,hidelinks]{hyperref}
\hypersetup{pdfauthor={Sławomir Dubiel},pdftitle={\PaperTitle},pdfsubject={\PaperSubject}}
\newcommand{\co}{\operatorname{lc}}
\newcommand{\F}{\mathbb F}

\newcommand{\bj}{\mathbf j}
\newcommand{\be}{\mathbf e}
\newcommand{\bz}{\mathbf z}
\newcommand{\bk}{\mathbf k}

\newcommand{\eop}{\unskip\nobreak\hspace{0.85em plus 1fill}\(\square\)}
\newcommand{\tit}[2]{\pdfbookmark[1]{#1. #2}{section#1}\par{\fontsize{16.5}{19.5}\selectfont\bfseries #1.\enspace#2\par}\vspace{3pt}}
\newcommand{\subt}[1]{\par\addvspace{7pt}{\fontsize{12.2}{14.6}\selectfont\bfseries #1\par}\nobreak}
\newcommand{\bibitemtext}[2]{\par\noindent\hangindent=8mm\hangafter=1\makebox[8mm][l]{[#1]}#2\par}
\newcommand{\prf}{\textit{\Prove.}\enspace}
\newcommand{\thm}[2]{\textbf{\Theorem\ #1\ (#2).}\enspace}
\newcommand{\lem}[1]{\textbf{\Lemma\ #1.}\enspace}
\newcommand{\pstart}{\setlength{\abovedisplayskip}{6.5pt plus 1.3pt minus 1.3pt}
\setlength{\belowdisplayskip}{6.5pt plus 1.3pt minus 1.3pt}
\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{5pt}}

\begin{document}
\pdfbookmark[1]{1. Problem and main theorem}{section1}
\pstart
\begingroup\linespread{1.035}\selectfont\setlength{\parskip}{3.4pt}\pstart
\begin{center}
{\fontsize{20.5}{23.6}\selectfont\bfseries Leading forms on two Cartesian grids\\[2pt]and reconstruction from a single degree\par}
\vspace{4pt}
{\fontsize{13.4}{15.5}\selectfont Sławomir Dubiel\par}
{\fontsize{11.3}{13.5}\selectfont Independent researcher\\
\href{mailto:slawomir.dubiel@gmail.com}{slawomir.dubiel@gmail.com}\par}
{\small Preprint v0.3\enspace\textperiodcentered\enspace 27 December 2026\enspace\textperiodcentered\enspace \href{https://doi.org/10.5281/zenodo.25689794}{doi:10.5281/zenodo.25689794}\par}
\end{center}
\begingroup\small\leftskip=5mm\rightskip=5mm
\textbf{Abstract.} For distinct sets \(X,Y\) of \(b\) elements of a field we describe the leading forms of polynomials vanishing on \(X^r\cup Y^r\) and give minimal generators of their ideal. The bivariate space in degree \(2b-1\) determines the ordered Euclidean profile and hence all spaces in every dimension \(r\ge2\). We determine exactly which other degrees suffice over the given field. The full rank functions for \(r=3,4\) also determine the profile. We give a uniqueness test for an unknown grid and a minimum-degree interpolant on the union of two arbitrary finite Cartesian products.\par
\endgroup

\subt{1.\quad Problem and main theorem}
Let \(K\) be any field. For a finite set \(Z\subset K^r\) and \(n\ge0\), put
\[
 L_n(Z)=\{H\in K[\bz]_n:\ \exists\,D,\ \deg D<n,\ (H+D)|_Z=0\},
 \qquad J(Z)=\bigoplus_{n\ge0} L_n(Z).
\]
The subscript \(n\) denotes homogeneous forms, including zero. We use total degree and set \(\deg0=-\infty\). Thus \(J(Z)\) is the ideal of leading forms of the vanishing ideal. How much of \(J\) can be recovered from a single space \(L_n\)?

Fix \(b\ge1\) and distinct sets \(X,Y\subset K\) of size \(b\). Write \(Z_r=X^r\cup Y^r\) and \(P_X(z)=\prod_{x\in X}(z-x)\). Starting with \(P_Y,P_X-P_Y\), take successive Euclidean remainders up to the last nonzero one. The \emph{profile} \(\lambda=(\ell_1,\ldots,\ell_\tau)\) is the ordered list of successive degree drops. Set
\[
 s_i=\sum_{j<i}\ell_j,\qquad a_i=b-s_i-\ell_i,\qquad
 d=\sum_i\ell_i=b-|X\cap Y| .
\]
\thm{1}{reconstruction} For \(H=\sum_{j=0}^{2b-1}h_j u^j v^{2b-1-j}\) one has
\begin{equation}
 \boxed{\quad H\in L_{2b-1}(Z_2)
 \iff h_{b+s_i+t}+h_{a_i+t}=0\quad(1\le i\le\tau,\ 0\le t<\ell_i).\quad}
\end{equation}
For fixed \(K,b\), two pairs of grids have the same space in (1) if and only if their ordered profiles agree. This is equivalent to equality of their ideals \(J(Z_r)\) for any one fixed \(r\ge2\), and also to equality for every such \(r\) at once.

The theorem uses the entire space of forms. An individual form need not determine the profile, and the profile need not determine the nodes. The proof in §§2--5 is constructive and includes characteristic two.

\subt{Two questions about zeros}
For given axes, (1) decides whether \emph{one common} polynomial can vanish on both squares. For unknown axes we ask whether \emph{every} completion of \(H\) vanishes on at most one square. Sections 8 and 9 answer this over an arbitrary field. Over \(\mathbb R\) and algebraically closed fields, \(b\) explicit tests suffice.

In §7 two pairs of grids have the same ranks in all degrees, yet only one admits \(v^5-u^4v\). Sections 15--17 show when omission of a single degree prevents reconstruction.\par\endgroup
\newpage
\linespread{1.145}\selectfont\pstart
\tit{2}{Two axes and a common polynomial basis}
Start with two arbitrary nonempty grids \(A=\prod_{\nu=1}^r A_\nu\) and \(B=\prod_{\nu=1}^r B_\nu\) in \(K^r\), where \(r\ge1\). Each axis is a finite set. The sizes may differ and the axes may overlap. In this section and the next two, \(m,M\) denote sizes in a single coordinate.

\subt{2.1.\quad Univariate division}
Fix a coordinate and suppress its index. Let \(P\) be the monic node polynomial of the larger axis and \(Q\) that of the smaller axis. In a tie take \(P\) from \(A\). Use the monic greatest common divisor and write
\[
 M=\deg P,\quad m=\deg Q,\quad G=\gcd(P,Q),\quad
 g=\deg G,\quad d=m-g .
\]
Set \(R_0=Q\), \(R_1=P\bmod Q\). For \(R_i\ne0\), \(i\ge1\), divide
\[
 R_{i-1}=D_iR_i+R_{i+1},\qquad
 \ell_i=\deg R_{i-1}-\deg R_i,\qquad s_i=\sum_{h<i}\ell_h.
\]
If \(R_1=0\) there are no blocks. Otherwise we stop at the last nonzero remainder. We have \(\sum_i\ell_i=d\). With \(S_0=0,\ S_1=1,\ S_{i+1}=S_{i-1}-D_iS_i\), we have
\begin{equation}
 S_iP\equiv R_i\pmod Q,\qquad \deg S_i=s_i \qquad(i\ge1,\ R_i\ne0).
\end{equation}
The first assertion follows from the recurrence. For the second, use \(\deg D_i=\ell_i\). The degree of \(D_iS_i\) strictly exceeds that of \(S_{i-1}\), so its leading term survives.

\subt{2.2.\quad Separating the two values}
For \(0\le j<g\) set \(F_j=z^j\) and \(w(j)=\infty\). For \(m\le j<M\) take \(F_j=z^{j-m}Q\). The remaining indices \(g\le j<m\) split into blocks. In block \(i\), for \(0\le t<\ell_i\), define
\begin{equation}
 \begin{aligned}
 j&=m-s_i-\ell_i+t,& w(j)&=M-m+2s_i+\ell_i,\\
 F_j&=\frac{z^tR_i}{\co R_i},&
 T_j&=\frac{Pz^tS_i}{\co S_i},\qquad c_i=\frac{\co R_i}{\co S_i}.
 \end{aligned}
\end{equation}
Here \(\co\) denotes the leading coefficient. Then \(\deg F_j=j\) and \(\deg T_j=M+s_i+t=j+w(j)\). On the larger axis \(T_j\) vanishes. On the smaller one it equals \(c_iF_j\) by (2). To keep the order \(A,B\) in every coordinate, set
\[
 (V_j,\eta(j))=
 \begin{cases}
 (T_j,c_i)& P=P_{A_\nu},\\
 (T_j-c_iF_j,-c_i)& P=P_{B_\nu},\ M>m.
 \end{cases}
\]
In either case \(V_j\) has values \((0,\eta(j)F_j)\) on the respective axes. The sign in the second row accounts for their order. The coefficient \(\eta(j)\ne0\) is constant throughout each block.

\lem{2} The monic polynomials \(F_j\) for \(0\le j<M\), \(V_j\) for \(g\le j<m\), and \(z^tPQ/G\) for \(t\ge0\) form a basis compatible with degree.

\prf The degrees fill the integer intervals \([0,M)\), \([M,M+d)\), and \([M+d,\infty)\) without repetition. The change of basis is unit triangular in each finite degree range.\eop
\newpage
\tit{3}{Minimum-degree interpolation}
Restore the coordinate index \(\nu\). Write \([c]=\{0,\ldots,c-1\}\), including \([0]=\varnothing\). Use the index sets
\[
 I_A=\prod_\nu [|A_\nu|],\quad I_B=\prod_\nu [|B_\nu|],\quad
 C=I_A\cap I_B,\quad C_0=\prod_\nu[g_\nu].
\]
Put \(F_{\bj}=\prod_\nu F_{\nu,j_\nu}(z_\nu)\), \(|\bj|=\sum_\nu j_\nu\), and
\begin{equation}
 \rho(\bj)=\min_\nu w_\nu(j_\nu),\qquad \bj\in C .
\end{equation}
We have \(\rho(\bj)=\infty\) precisely on \(C_0\). Interpolate the data on \(A\) and on \(B\) separately in the bases \(F_{\bj}\) indexed by their respective boxes. Each is a product of univariate bases of consecutive degrees. This gives unique coefficient tables \(\alpha\) and \(\beta\).

\thm{3}{degree for prescribed values} The data admit a common interpolant if and only if \(\alpha_{\bj}=\beta_{\bj}\) on \(C_0\). When they do, its least possible degree is
\begin{equation}
 \max\left\{
 \begin{aligned}
 &\max_{\bj\in I_A,\ \alpha_{\bj}\ne0}|\bj|,\quad
   \max_{\bj\in I_B,\ \beta_{\bj}\ne0}|\bj|,\\[-1pt]
 &\max_{\bj\in C,\ \alpha_{\bj}\ne\beta_{\bj}}
                 \bigl(|\bj|+\rho(\bj)\bigr)
 \end{aligned}\right\},
 \qquad \max\varnothing=-\infty.
\end{equation}

\prf On the common nodes of an axis, every \(F_{\nu,j}\) with \(j\ge g_\nu\) vanishes because it is divisible by \(G_\nu\). The remaining polynomials give a basis on the intersection. Thus equality on \(C_0\) expresses precisely agreement of values on \(A\cap B\). If the intersection is empty the condition is vacuous.

\textit{Construction.} Start with \(\sum_{\bj\in I_A}\alpha_{\bj}F_{\bj}+\sum_{\bj\in I_B\setminus I_A}\beta_{\bj}F_{\bj}\). A term indexed on only one side vanishes on the other grid because some factor contains the node polynomial of the smaller axis. For every \(\bj\in C\) with \(\alpha_{\bj}\ne\beta_{\bj}\), choose the least \(\nu\) attaining (4) and add
\begin{equation}
 \frac{\beta_{\bj}-\alpha_{\bj}}{\eta_\nu(j_\nu)}\,
 V_{\nu,j_\nu}(z_\nu)\prod_{\mu\ne\nu} F_{\mu,j_\mu}(z_\mu).
\end{equation}
This term changes only coefficient \(\bj\) on \(B\), leaving all values on \(A\) unchanged. Its degree is \(|\bj|+\rho(\bj)\).

\textit{Optimality.} Expand any interpolant in products of the bases of Lemma 2. These products have distinct leading monomials, so the change of basis preserves the total degree filtration. Each product contributes to at most one index across the two tables. A factor from the family \(z^tPQ/G\) makes both contributions zero.

At a fixed index \(\bj\) the least cost is \(|\bj|\). In the common box, a product of \(F\)'s gives equal coefficients. Separating them requires at least one \(V\). Each such substitution raises the degree by at least \(\rho(\bj)\). No other index can affect these coefficients. This proves all lower bounds in (5).\eop
\newpage
\tit{4}{Coefficient equations in every degree}
Write \(H=\sum_{|\bk|=n}h_{\bk}\bz^{\bk}\), where \(\bz^{\bk}=\prod_\nu z_\nu^{k_\nu}\), and let \(\be_\nu\) be a coordinate unit vector. Retain the notation of §§2--3.

\thm{4}{full criterion} A form \(H\) belongs to \(L_n(A\cup B)\) if and only if it satisfies both families of equations
\begin{align}
 h_{\bj}&=0
 &&(\bj\in I_A\cup I_B,\ |\bj|=n),\\
 \sum_{\nu:\ w_\nu(j_\nu)=\rho(\bj)}
    \eta_\nu(j_\nu)\,h_{\bj+\rho(\bj)\be_\nu}&=0
 &&(\bj\in C\setminus C_0,\ |\bj|+\rho(\bj)=n).
\end{align}
The equations are independent and have pairwise disjoint supports. Equation (8) includes every coordinate attaining the minimum.

\prf Let \(E_{\le n}\) denote the image of evaluation through degree \(n\) on \(A\cup B\), with \(E_{\le -1}=0\). A form \(H\) lies in \(L_n\) precisely when its image in \(E_{\le n}/E_{\le n-1}\) is zero. In this quotient we may replace each monomial by the product from Lemma 2 with that leading term. Their difference has smaller degree.

At index \(\bj\), the product of the \(F\)'s supplies a first direction in degree \(|\bj|\) provided \(\bj\in I_A\cup I_B\). This gives (7). Outside both boxes that product vanishes. For an index belonging to only one box, or to \(C_0\), the full space of possible data at that index has now been reached.

For \(\bj\in C\setminus C_0\) the first direction is \((1,1)\). A second one becomes available in degree \(|\bj|+\rho(\bj)\) by Theorem 3. All finite weights are positive. Thus at this degree only products with one \(V\), in a coordinate of minimum weight, can supply the second direction. Their coefficients on the two grids are \((0,\eta_\nu(j_\nu))\), and their leading exponents are \(\bj+\rho(\bj)\be_\nu\). The coefficient of the second direction must vanish. This gives (8). Every later contribution to this index is already available in lower degrees.

In (8) exactly one exponent reaches or exceeds \(M_\nu\), and the rest are below \(m_\mu\). The degree of the \(V\) factor determines its index. Hence no monomial occurs in two equations. Every equation has a nonzero coefficient. If all the equations hold, then \(-H|_{A\cup B}\in E_{\le n-1}\). The construction in (6) supplies the desired completion.\eop

\subt{4.1.\quad Rank increments}
Write \(h_Z(T)=\sum_{n\ge0}(\dim E_{\le n}-\dim E_{\le n-1})T^n\) for \(Z=A\cup B\). Counting the equations gives
\begin{equation}
 h_Z(T)=\sum_{\bj\in I_A\cup I_B}T^{|\bj|}
       +\sum_{\bj\in C\setminus C_0}T^{|\bj|+\rho(\bj)} .
\end{equation}
At \(T=1\) this gives \(|A|+|B|-|A\cap B|\). Axis sizes and degree drops determine all dimensions. The relative factors \(\eta_\nu\) in (8) can change the spaces themselves. Section 10 gives an example.
\newpage
\tit{5}{Reading the profile from one degree}
Return to \(A=X^r,\ B=Y^r\) from §1, where \(\tau\) counts the blocks. Every coordinate has the same node polynomials \(P_X,P_Y\), index intervals and scalar factors. Write
\[
 B_i=[a_i,b-s_i)\cap\mathbb Z,\qquad w_i=2s_i+\ell_i .
\]
The weight is \(w_i\) throughout \(B_i\) and infinite below \(b-d\). Since \(w_{i+1}-w_i=\ell_i+\ell_{i+1}>0\), equal finite weights come from the same block. In (8) we can cancel a common nonzero scalar, including in positive characteristic. What remains is a sum of coefficients.

\subt{5.1.\quad Proof of Theorem 1}
In two variables at degree \(2b-1\), equation (7) imposes no conditions, since two indices less than \(b\) sum to at most \(2b-2\). Consider a pair \(\bj=(j_1,j_2)\) with minimum weight \(w_i\) contributing to (8). We have
\[
 j_1,j_2\le b-s_i-1,\qquad j_1+j_2=2b-1-w_i=2a_i+\ell_i-1.
\]
Consequently \(j_1,j_2\ge a_i\). Both coordinates lie in \(B_i\), so
\[
 (j_1,j_2)=(a_i+t,a_i+\ell_i-1-t),\qquad 0\le t<\ell_i .
\]
Raising the first coordinate gives \(u\) the exponent \(b+s_i+t\), while raising the second leaves it at \(a_i+t\). This is exactly (1). Even if \(j_1=j_2\), the two monomials differ because \(w_i>0\). No division by two is involved.

Given the space \(L\) in (1), its codimension \(d\) counts the disjoint pairs. Start at \(s=0\). While \(s<d\), there is exactly one index \(a<b\) such that \(h_{b+s}+h_a\) vanishes on all of \(L\). Any other low coefficient belongs to a different pair or is free. Record \(b-s-a\) as the next length and advance \(s\) by this amount. This recovers every block in order.

Conversely, (7)--(8) after cancellation determine \(J(Z_r)\) for every \(r\). Moreover,
\[
 J(Z_r)\cap K[z_1,z_2]=J(Z_2).
\]
In any lift of a form in two variables, substitute \(z_3=\cdots=z_r=z_1\). Lower degrees remain lower, and this embedding takes \(Z_2\) into \(Z_r\). Conversely we can simply ignore the extra variables. This proves the theorem.\eop

\subt{5.2.\quad Inclusion of spaces}
Write \(L_\lambda\) for the space in (1). Then \(L_\lambda\subseteq L_\mu\) precisely when \(\mu\) is a prefix of \(\lambda\) consisting of whole blocks. Each relation required by \(\mu\) must be one of the disjoint pairs in \(\lambda\), since no other high and low coefficients have identically zero sum. Reading from \(s=0\) gives the same lengths up to the end of \(\mu\). The converse follows by retaining just the prefix equations.
\newpage
\begingroup\linespread{1.145}\selectfont\setlength{\parskip}{2.6pt}\pstart
\tit{6}{Generators of the leading-form ideal}
Set \(J_r(\lambda)=J(Z_r)\). A finite set of polynomials in the vanishing ideal of the two grids is an H-basis if its leading forms generate~\(J(Z_r)\).

\thm{5}{generators and minimality} The ideal \(J_r(\lambda)\) is generated by
\begin{equation}
 z_\nu^{b+d}\quad(1\le\nu\le r),\qquad
 (z_\nu z_\mu)^{a_i}(z_\nu^{w_i}-z_\mu^{w_i})
 \quad(\nu<\mu,\ 1\le i\le\tau).
\end{equation}
The minimum size of an H-basis is \(r+(\tau-\mathbf1_{d=b})\binom r2\).

\prf The pure powers lift to \(P_XP_Y/\gcd(P_X,P_Y)\) in each variable. In the variables \(u,v\), the binomial from block \(i\) is the leading form of the polynomial
\[
 V_{a_i}(u)F_{a_i}(v)-F_{a_i}(u)V_{a_i}(v).
\]
By §2 this polynomial vanishes on both grids.

\textit{Generation.} For \(0\le t<\ell_i\) and \(c\ge b-s_i\), reduction by the binomial of block \(i\) gives
\begin{equation}
 u^{b+s_i+t}v^c \equiv u^{a_i+t}v^{c+w_i}.
\end{equation}
The new high exponent is at least \(b+s_i+\ell_i\). Either it reaches \(b+d\), or it belongs to a later block \(j\), in which case \(a_i+t\ge b-s_j\). Repeat with the variables interchanged. The block index increases strictly, so we reach a multiple of a pure power in (10). In particular this reduces \(u^bv^b\).

Consider a monomial with one exponent \(b+s_i+t\) and all others below \(b\). If another coordinate has smaller weight, its index belongs to an earlier block and serves as \(c\) in (11). Otherwise (8) applies. The kernel of each coefficient sum is spanned by differences of two participating monomials. Each such difference is a multiple of a binomial in (10), since both low indices are at least \(a_i\). Monomials with all exponents low are excluded by (7).

\textit{Minimality.} The dimension of \(J_r/\mathfrak m J_r\), where \(\mathfrak m=(z_1,\ldots,z_r)\), is a lower bound on the number of generators. When \(a_i>0\), both terms require this pair of variables. No other generator has a term dividing either one. Earlier blocks have too large a low exponent and later blocks too large a high exponent. The resulting classes are independent. If \(d<b\), the same holds for the pure powers.

If \(d=b\), the last block gives differences of pure powers of exponent \(b+s_\tau\). They have rank \(r-1\), attained on any spanning tree. In that degree \(\mathfrak m J_r\) has no pure terms. Starting at \((b,b)\), step (11) with \(t=0,\ c=b-s_i\) moves exactly to the next block. We reach \((2b,0)\) or \((0,2b)\). By symmetry the two powers are congruent modulo the binomials. One power suffices. It is necessary since in degree \(2b\) every element of \(\mathfrak m J_r\) vanishes on the diagonal. The lifts form an H-basis.\eop

\subt{6.1.\quad Counting the distinct spaces}
Over \(\mathbb R\) or any algebraically closed field, every composition of each \(1\le d\le b\) occurs. By Theorem 1 there are exactly \(\sum_{d=1}^b2^{d-1}=2^b-1\) distinct spaces.

Given \(\ell_1,\ldots,\ell_\tau\), choose monic \(D_i\) of degrees \(\ell_i\). Set \(R_\tau=1,R_{\tau+1}=0\) and work backwards by \(R_{i-1}=D_iR_i+\varepsilon R_{i+1}\) with \(\varepsilon\ne0\). Consecutive terms are coprime and have the prescribed degrees. Any two distinct members of \(R_0+cR_1\) have no common root. They yield the given profile because rescaling a remainder preserves its degree.

Over an algebraically closed field take \(D_1'\ne0\). The derivative of \(R_0/R_1\) has polynomial part \(D_1'\), so it is nonzero. A multiple root must be a zero of this derivative, excluding only finitely many \(c\). Over \(\mathbb R\) choose \(\prod D_i\) with simple real roots. For small \(\varepsilon\ne0\) and \(c\), the signs at the ends of disjoint isolating intervals remain opposite. Finally adjoin \(b-d\) common nodes.\eop
\endgroup
\newpage
\tit{7}{What the ranks retain}
Let \(U_c(T)=1+\cdots+T^{c-1}\), \(U_0(T)=0\), and \(h_r=h_{Z_r}\) as in (9). The affine Hilbert function is \(n\mapsto\dim E_{\le n}\). Its first differences are the coefficients of \(h_r\).

\thm{6}{dimensions} For \(X,Y\) as in §1 we have
\begin{equation}
 h_r(T)=U_b(T)^r+
 \sum_{i=1}^{\tau} T^{2s_i+\ell_i}
 \left(U_{b-s_i}(T)^r-U_{b-s_i-\ell_i}(T)^r\right).
\end{equation}
The least degree sufficient for interpolating arbitrary values on \(Z_r\) is
\begin{equation}
 D_r=r(b-1)+\max_i\{\ell_i-(r-2)s_i\}.
\end{equation}
For fixed \(b\), two bivariate Hilbert functions agree if and only if the multisets of drops agree, including multiplicities.

\prf The minimum weight is \(w_i\) precisely when all indices are less than \(b-s_i\) and at least one is at least \(b-s_i-\ell_i\). This gives (12). Each parenthesis has nonnegative coefficients and degree \(r(b-s_i-1)\). Taking the degree of the sum gives (13).

For \(r=2\) multiply by \((1-T)^2\). The terms \(2(T^{b+s_i}-T^{b+s_i+\ell_i})\) sum to \(2T^b(1-T^d)\). Simplification gives
\begin{equation}
 (1-T)^2h_2(T)=1+T^{2b}-2T^{b+d}
             +\sum_i\left(T^{2b+\ell_i}-T^{2b-\ell_i}\right).
\end{equation}
This identity is in \(\mathbb Z[T]\). For \(j\ge1\), the coefficient of \(T^{2b+j}\) counts the drops of length \(j\). Conversely, the multiset also gives \(d\), and hence determines (14).\eop

\subt{7.1.\quad Two identical Hilbert functions with different answers}
Over \(\mathbb Q\) take \(H=v^5-u^4v\) and \(b=3\). The table gives evaluation ranks through the indicated degree. The last column records whether \(H\) admits a common completion.
\begin{center}\small
\begin{tabular}{@{}llc@{\qquad}rrrrrrr@{\quad}c@{}}
\toprule
\(X\)&\(Y\)&\(\lambda\)&0&1&2&3&4&5&6&\(H\in L_5\)\\
\midrule
\(\{-5,-4,3\}\)&\(\{-2,1,5\}\)&\((1,2)\)&1&3&6&10&14&17&18&yes\\
\(\{-3,-1,3\}\)&\(\{-2,0,1\}\)&\((2,1)\)&1&3&6&10&14&17&18&no\\
\(\{-5,-4,3\}\)&\(\{-3,-2,5\}\)&\((1,1,1)\)&1&3&6&10&15&18&18&no\\
\bottomrule
\end{tabular}
\end{center}
In the first row \(P_X-P_Y=10(z^2-7)\) and the next remainder is \(-18\). The function \((z-4)P_X(z)\) is zero on \(X\) and equals \(180\) on \(Y\). A completion is therefore
\[
 W(u,v)=v\big((v-4)P_X(v)-(u-4)P_X(u)\big).
\]
Rows two and three require \(h_0+h_5=0\), but the sum is \(1\). Row one pairs \(h_0\) with \(h_4\).
\newpage
\tit{8}{Uniqueness of an unknown grid}
Fix \(b,r,K\) as in §1, with \(r\ge2\). A nonzero form \(H\) of degree \(n\) \emph{guarantees uniqueness} if for every \(D\) with \(\deg D<n\) there is at most one subset \(X\subset K\) of size \(b\) such that \(H+D\) vanishes on \(X^r\). The set \(X\) may depend on \(D\).

A profile is \emph{attainable} if it comes from distinct \(b\)-element subsets of \(K\). Write \(\mathcal M_b(K)\) for the attainable profiles with no shorter attainable nonempty prefix of whole blocks.

\thm{7}{global test} A form \(H\) guarantees uniqueness if and only if
\begin{equation}
 H\notin\bigcup_{\lambda\in\mathcal M_b(K)} J_r(\lambda).
\end{equation}
No profile on this list can be deleted if the test is to work in all degrees. Each is indispensable already for \(r=2,\ n=2b-1\).

\prf Failure of uniqueness means that a pair has a common completion. Apply Theorem 4 to each such pair. If \(\mu\) is a prefix of \(\lambda\), then \(J_r(\lambda)\subseteq J_r(\mu)\). The pure powers for \(\lambda\) are divisible by those for \(\mu\). In each term of an additional binomial from (10), some exponent is at least \(b+\sum_j\mu_j\), so the binomial belongs to \(J_r(\mu)\). The converse for inclusion follows by restricting to two variables and applying §5.2. This proves (15).

For irredundancy, fix \(\lambda\in\mathcal M_b(K)\). Existence of a pair gives \(|K|\ge b+1\). Choose distinct \(\xi_0,\ldots,\xi_{b-1}\in K^\times\). In (1) take
\[
 h_{b+p}=\xi_p\quad(0\le p<b),\qquad h_{a_i+t}=-\xi_{s_i+t}
 \quad(0\le t<\ell_i),
\]
and set the remaining coefficients of index below \(b\) to zero. Exactly the specified sums across the two halves vanish. Every profile admitting this form is a prefix of \(\lambda\). Only \(\lambda\) itself is attainable among these prefixes. The same form in the first two variables works for \(r>2\) by §5.1.\eop

\subt{8.1.\quad Sharp degree threshold}
For \(|K|\ge b+1\) the highest degree in which some form guarantees uniqueness is \(N=r(b-1)+1\). In degree \(N\) take
\[
 H_*=z_1^b\prod_{\nu=2}^r z_\nu^{b-1}.
\]
If the first drop is \(k\), at \(\bj=(b-k,b-1,\ldots,b-1)\) all weights in (8) equal \(k\), and the sum after cancellation is \(1\). For degrees from \(b\) to \(N\), take any monomial divisor of \(H_*\) divisible by \(z_1^b\). A common completion multiplied by the missing factor would contradict the claim for \(H_*\). For one chosen grid simply replace \(z_1^b\) by \(P_X(z_1)\).

Above \(N\), fix two axes sharing \(b-1\) elements. They have profile \((1)\). By (13) we can interpolate \(-H\) on their grids in degree at most \(N\), giving a common completion. Below degree \(b\) no nonzero polynomial vanishes on an entire grid.
\newpage
\tit{9}{The ground field and single-block tests}
For \(r=2,\ n=2b-1\) define the vector
\begin{equation}
 \mathcal V_k(H)=\bigl(h_{b-k+t}+h_{b+t}\bigr)_{0\le t<k},
 \qquad 1\le k\le b .
\end{equation}

\thm{8}{field criterion} For fixed \(K,b\) the equivalence
\[
 H\ \text{guarantees uniqueness}
 \quad\Longleftrightarrow\quad \mathcal V_k(H)\ne0\ \ \text{for every }1\le k\le b
\]
holds for every nonzero form of this degree if and only if all profiles \((k)\), \(1\le k\le b\), are attainable.

\prf If \(H\) has a common completion on two grids, the first block in (1) gives \(\mathcal V_k(H)=0\) for the first drop \(k\). Conversely, when the profile \((k)\) is attainable, this one vector condition suffices.

For necessity fix \(k\). Set \(h_{b-1}=-1,\ h_{b+k-1}=1\), and also \(h_{b+k}=1\) if \(k<b\). Set all other coefficients to zero. Then \(\mathcal V_k(H)=0\). For \(j\ne k,k+1\) the last entry of \(\mathcal V_j\) is \(-1\). In \(\mathcal V_{k+1}\), if defined, the penultimate entry is \(1\). A further block after \(k\) would pair \(h_{b+k}=1\) with zero in its first equation. Thus this \(H\) forces precisely the profile \((k)\).\eop

\subt{9.1.\quad Attainability and the Prouhet--Tarry--Escott problem}
Removing a common factor from the two node polynomials lowers every degree by the same amount. Profile \((k)\) occurs precisely when \(|K|\ge b+k\) and there are two monic degree \(k\) polynomials, each split into \(k\) distinct linear factors over \(K\), differing by a nonzero constant. The root sets are disjoint. Adjoin \(b-k\) new common roots.

Over \(\mathbb Q\), for \(k\ge2\), Newton's identities give equivalence to equal power sums of orders \(1\) through \(k-1\) for distinct sets of size \(k\). Clearing denominators gives an ideal solution of the Prouhet--Tarry--Escott problem with distinct entries [4]. Over a finite field the analogue is a degree \(k\) polynomial constant on each of two disjoint \(k\)-sets [7, 12], with enough remaining nodes for the common factor.

\subt{9.2.\quad An obstruction over \(\mathbb F_8\)}
For \(b=3,\ H=u^5-u^2v^3\) only \(\mathcal V_3\) vanishes. Profile \((3)\) requires two disjoint triples whose node polynomials agree up to a constant and whose sums, in particular, are equal. The sum of the field elements is zero. In characteristic two the two distinct remaining elements would have to sum to zero, which is impossible.

\subt{9.3.\quad Reading the test}
By §6.1, over \(\mathbb R\) and algebraically closed fields the \(b\) tests suffice. For a prescribed \(k\), vanishing of \(\mathcal V_k(H)\) is then equivalent to existence of a pair with first drop \(k\) and a common completion. For a pair fixed in advance the remaining blocks in (1) must also be checked.
\newpage
\begingroup\linespread{1.08}\selectfont\setlength{\parskip}{3.5pt}\pstart
\tit{10}{Data and coefficients on unequal axes}
\subt{10.1.\quad Three equal weights and three distinct factors}
Over \(\mathbb Q\) consider two grids in the variables \(u,v,w\), with \(35\) distinct points in their union and one point in common.
\[
 \begin{aligned}
 A&=\{0,1,2\}\times\{0,4\}\times\{0,1,4\},\\
 B&=\{0,3\}\times\{0,1,2\}\times\{0,2,3\}.
 \end{aligned}
\]
For \(\bj=(1,1,1)\) we have \(F_1(z)=z\) in each coordinate. The lifted polynomials follow from §2 and can also be checked by direct substitution.
\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule
\(\nu\)&\(V_{\nu,1}(z)\)&\(w_\nu(1)\)&\(\eta_\nu(1)\)\\
\midrule
1 & \(z(z-1)(z-2)\) & 2 & \(2\)\\
2 & \(z(z-1)(z-2)-6z\) & 2 & \(-6\)\\
3 & \(z(z-1)(z-4)\) & 2 & \(-2\)\\
\bottomrule
\end{tabular}
\end{center}
In degree \(5\) the condition in (8) for this cell is
\begin{equation}
 2h_{311}-6h_{131}-2h_{113}=0.
\end{equation}
The form \(3u^3vw+uv^3w\) satisfies this condition and has no terms in the other equations. An explicit completion is
\[
 3u(u-1)(u-2)vw+u\big(v(v-1)(v-2)-6v\big)w.
\]
Both terms vanish on \(A\). On \(B\) their values are \(6uvw\) and \(-6uvw\). In contrast, \(u^3vw-uv^3w\) gives \(8\) in (17) and has no completion. An unweighted sum would give the wrong answer for both forms.

Now multiply both first axes by \(2\). Profiles and weights agree, yet \(\eta_1\) changes from \(2\) to \(8\). For the first form the left side of (17) becomes \(18\). The ranks through degree \(5\) are \(1,4,10,20,29,34\) in each case. Appending that form to the columns through degree \(4\) gives ranks \(29\) and \(30\), respectively.
\subt{10.2.\quad Computational cost and scope}
Let \(a_\nu=|A_\nu|,\ b_\nu=|B_\nu|,\ M_\nu=\max(a_\nu,b_\nu)\), and \(N=|A\cup B|\). On each axis form the evaluation matrix \(E_\nu=(F_{\nu,j}(x))_{x,j}\). Applying \(E_\nu^{-1}\) to successive fibres of the value table gives the coefficients. In direction \(\nu\) the table for \(A\) has \(|A|/a_\nu\) fibres of length \(a_\nu\).

With ordinary dense arithmetic, returning the result as a sum of at most \(N\) products of univariate factors, the construction takes
\[
 O\left(\sum_\nu M_\nu^3+|A|\sum_\nu a_\nu+|B|\sum_\nu b_\nu\right)
\]
field operations. The number of products is bounded by (9) at \(T=1\). For equal side lengths \(b\) and \(r\ge2\) the bound is \(O(rb^{r+1})\) operations. It excludes expansion into monomials and the bit cost of rational arithmetic. No numerical stability under rounding is assumed.

Over a finite field, summing the coefficients of (9) through degree \(n\) gives the dimension of the evaluation code on \(A\cup B\), in the sense of [10]. Its minimum distance is a separate question.
\par\endgroup
\newpage
\tit{11}{Rank defect for two rectangular grids}
Consider the grid sizes that occur in interpolation at Padua-like points [9, 11]. In each coordinate the two node sets are disjoint. No ordering of the nodes is assumed. For \(a\ge1,\ c\in\{a,a+1\}\), take
\[
 (|A_1|,|A_2|)=(a+1,c),\qquad (|B_1|,|B_2|)=(a,c),
 \qquad n=a+c-1 .
\]
We have \(N=c(2a+1)=\binom{n+2}{2}\), so the evaluation matrix through degree \(n\) is square. Let \(\lambda_x,\lambda_y\) be the profiles from §2 of the two axes, of total sizes \(a,c\), respectively. For a profile \(\lambda\) let \(\pi_\lambda\) reverse each consecutive block in place, that is,
\[
 \pi_\lambda(s_i+t)=s_i+\ell_i-1-t,\qquad
 D(\lambda)=\sum_i\left\lfloor\ell_i^2/4\right\rfloor.
\]
\thm{9}{rank defect} With \(\delta=N-\dim E_{\le n}\), we have
\begin{equation}
 \delta=\#\{(p,q)\in[a]\times[c]:
         q\le\pi_{\lambda_x}(p),\ p<\pi_{\lambda_y}(q)\}.
\end{equation}
Moreover, with \(D_x=D(\lambda_x)\) and \(D_y=D(\lambda_y)\),
\begin{equation}
 \max(D_x,D_y)\le\delta\le D_x+D_y .
\end{equation}
\textit{Full-rank corollary.} Arbitrary values determine a unique polynomial of degree at most \(n\) if and only if all drops on both axes equal one.

\prf Every index of \(I_A\cup I_B\) has degree at most \(n\). For a common index write \(j_1=a-1-p,\ j_2=c-1-q\). In (9) the second contribution occurs above degree \(n\) precisely when both weights exceed \(1+p+q\). By (3),
\[
 w_x(j_1)=2+p+\pi_{\lambda_x}(p),\qquad
 w_y(j_2)=1+q+\pi_{\lambda_y}(q).
\]
Thus the two inequalities give exactly the conditions in (18).

For fixed \(p\) the first inequality allows \(1+\pi_{\lambda_x}(p)\) choices of \(q\). At most \(p+1\) fail the second since \(\pi_{\lambda_y}\) is a permutation. For fixed \(q\) the second allows \(\pi_{\lambda_y}(q)\) choices of \(p\), since \(c-1\le a\). At most \(q\) fail the first. Summing positive parts gives the two lower bounds, since
\[
 \sum_p(\pi_\lambda(p)-p)_+
 =\sum_i\sum_{t=0}^{\ell_i-1}(\ell_i-1-2t)_+=D(\lambda),
 \qquad x_+=\max(x,0).
\]
For the upper bound split the pairs into \(q>p\) and \(q\le p\). The first inequality bounds the former by \(D_x\), and the second bounds the latter by \(D_y\).\eop

\textit{Example.} For \(a=c=2\) over \(\mathbb Q\), take horizontal axes \(\{0,1,2\},\{3,4\}\) and vertical axes \(\{-2,2\},\{-1,1\}\). The profiles \((1,1),(2)\) give rank \(9\) out of \(10\). Replacing \(\{-1,1\}\) by \(\{1,3\}\) restores full rank.
\newpage
\tit{12}{A four-block profile over the field of order 37}
\textbf{Computer-assisted result.} For \(K=\F_{37}\) and \(14\le b\le23\) the profile \((10,1,1,2)\) belongs to \(\mathcal M_b(K)\). Thus the list in §8 cannot be restricted to attainable profiles of at most three blocks. The results in §§1--11 do not depend on this computation.

\subt{12.1.\quad Existence}
For \(b=14\) take the disjoint axes
\[
 \begin{aligned}
 X&=\{1,2,4,6,8,9,10,11,13,14,16,18,19,21\},\\
 Y&=\{3,5,7,12,17,20,23,26,27,28,29,33,34,36\}.
 \end{aligned}
\]
The degrees in the algorithm of §1 are \(14,4,3,2,0\). We may adjoin the same \(b-14\) nodes to both axes from the nine remaining field elements. The drops are unchanged.

\subt{12.2.\quad Excluding shorter prefixes}
If one of \((10),(10,1),(10,1,1)\) occurred, removing the common nodes would give disjoint axes of size \(10,11,12\), respectively. Denote this size by \(d\). A first drop of at least \(10\) is equivalent to agreement of the nine coefficients following the monic term. Since \(37>9\), Newton's identities make this equivalent to agreement of power sums of orders \(1\) through \(9\).

Subtract the common mean from the nodes of both axes. Since \(37\nmid d\), this is the unique translation making the sum zero. Translation preserves all remainder degrees because the substitution \(z\mapsto z+c\) carries each division to a division with the same bound on the remainder degree. Each orbit of sets has size \(37\).

\begin{center}\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
\(d\)&\(\binom{37}{d}/37\)&matching pairs&disjoint&profiles of disjoint pairs\\
\midrule
10&9\,414\,328&0&0&\(\varnothing\)\\
11&23\,107\,896&0&0&\(\varnothing\)\\
12&50\,067\,108&21&21&\(18\,(10,2),\quad 3\,(12)\)\\
13&96\,282\,900&273&0&\(\varnothing\)\\
14&165\,056\,400&1\,683&45&\(36\,(10,1,1,2),\quad9\,(10,2,2)\)\\
\bottomrule
\end{tabular}
\end{center}
Pairs are unordered and consist of distinct normalized sets. The first three rows exclude every shorter prefix. In particular \((10,2)\) is not a prefix of \((10,1,1,2)\). The last two rows provide an additional check.

\subt{12.3.\quad Reproduction procedure}
Choose \(d-1\) elements of \(\{0,\ldots,36\}\) in increasing order. Append the negative sum modulo \(37\) only if it exceeds the last chosen element. This lists each normalized set once. Group by all eight power sums of orders \(2\) through \(9\). Examine every pair in each group, discard pairs with nonempty intersection and compute the remaining profiles by division. The program \texttt{momenty.cpp} also recovers the drops by column elimination. Results are in \texttt{momenty.tsv}.
\newpage
\tit{13}{Relation to classical decompositions}
\subt{13.1.\quad A Hankel matrix for two squares}
Return to \(P=P_X,\ Q=P_Y\). For a fixed grid, division by its monic node polynomials preserves the total degree bound [2]. Every polynomial of degree at most \(2b-1\) vanishing on \(X^2\) has the form
\[
 P(u)A(u,v)+P(v)B(u,v),\qquad \deg A,\deg B\le b-1.
\]
The remainder has both partial degrees below \(b\) and vanishes on the grid, so it is zero. Use the same letters for the coefficient matrices of \(A,B\), with the exponent of \(u\) indexing rows. Let \(M\) represent multiplication by \(P\) modulo \(Q\) in the ascending monomial basis. Vanishing on \(Y^2\) is equivalent to \(MA+BM^\top=0\).

Using expansions at infinity, for \(0\le i,j<b\) put
\[
 C_{ij}=[z^{-1}]\frac{z^{i+j}}{Q(z)},\qquad S=CM,\qquad
 S_{ij}=[z^{-1}]\frac{z^{i+j}(P(z)-Q(z))}{Q(z)}.
\]
Reduction modulo \(Q\) changes only the polynomial part of the quotient. This gives the last identity and the symmetry of \(S\). The matrix \(C\) has ones on its antidiagonal and zeros for \(i+j<b-1\). Thus
\begin{equation}
 SU+LS=0,\qquad U=AC^\top,\qquad L=CB .
\end{equation}
The matrices \(U,L\) are upper and lower triangular respectively, with diagonals \(h_{b+i}\) and \(h_{b-1-i}\).

\subt{13.2.\quad Factorization without an extra hypothesis}
Here \(J_c\) denotes the reversal matrix of size \(c\). The columns of \(F\) are the \(F_j\) of §2. The columns of \(E\) are \(z^t S_i/\co S_i\) at positions \(s_i+t<d\) and, at positions \(p\ge d\), the polynomials \(z^{p-d}Q/G\). Both matrices are upper unit triangular. Equations (2)--(3) give
\begin{equation}
 \begin{aligned}
 D&=\operatorname{diag}(c_1J_{\ell_1},\ldots,c_\tau J_{\ell_\tau},0_{b-d}),\\
 ME&=FJ_bD,\qquad S=(CFJ_b)\,D\,E^{-1}.
 \end{aligned}
\end{equation}
The factor \(CFJ_b\) is lower unit triangular. More generally, a block \(B_0\) with zeros for \(i+j<c-1\) and nonzero antidiagonal entries satisfies \(B_0=(B_0J_c)J_c\). The factor \(B_0J_c\) is invertible lower triangular and can be absorbed on the left.

Substituting (21) into (20) and cancelling the outer factors yields \(DU'+L'D=0\). Triangular conjugations preserve the diagonals. Entry \((s_i+\ell_i-1-t,s_i+t)\) recovers (1). Conversely, take \(U',L'\) diagonal and undo the transformations. The link between Euclidean division and Hankel factorizations is classical [6, 8].

\subt{13.3.\quad Reversing the change of variables}
Every pair of triangular matrices \(U,L\) with the prescribed diagonals gives \(A=U(C^\top)^{-1}\), \(B=C^{-1}L\). Both matrices vanish for \(i+j>b-1\). Indeed, \(C^{-1}\) and \((C^\top)^{-1}\) have zeros on that side of the antidiagonal and ones on it. Multiplication by the respective triangular factors preserves those zeros. This recovers the degree bound and the prescribed leading form.
\newpage
\tit{14}{Scope of the results and computational checks}
\subt{14.1.\quad Relation to previous work}
Alon [2, Thm. 1.1] gives a degree-controlled decomposition on a single grid. The duality of Davis, Geramita and Orecchia [13] is also available for points in a complete intersection. Aichinger and Hauser [1, §6] give generators of the vanishing ideal of a union of two grids. When the axis sets are incomparable by inclusion in at most one coordinate, their proof also yields a Gröbner basis for a degree-compatible order. For \(X^2,Y^2\) in §1 both pairs of axes are incomparable.

Existence of a common basis for two flags is classical [14, §5.1]. The numbers \(w(j)\) in (3) are closely related to Jordan block lengths for complete intersections in two variables [3, §2]. For \(m>g\), removing the common factor and homogenizing give generators of degrees \(m-g,M-g\). Within the hypotheses of [3], the lengths \(M-m+2s_i+\ell_i\), each with multiplicity \(\ell_i\), agree with the description by compositions read in reverse order.

The homogeneous ideals are related by the exact sequence for a union [15]. With homogenizing variable \(t\), the quotient by the sum of the two ideals is a tensor product of the axis quotients over \(K[t]\). The lengths of cyclic summands combine by taking minima, as in [5]. These facts account for the structure of (9).

Section 11 uses a grid shape studied in [11]. Floater [9] proves unisolvence for interlacing grids. Formula (18) also measures the defect for singular configurations. The main claims to compare with the literature are (1) and (8) in the original coefficients and the reconstruction in §5. We make no claim of historical priority.

The operator in §3 is an instance of degree-reducing interpolation [16]. For lower sets [17] the coordinate sets can be nested by ordering the nodes. No nesting is assumed here. Section 23 gives further comparisons.

\subt{14.2.\quad Checks on the nodes}
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Check & Count & Discrepancies\\
\midrule
Pairs with repeated axes, \(2\le r\le6\) & 2\,243 & 0\\
Matrix columns in the preceding check & 1\,022\,235 & 0\\
Interpolation tasks on two products & 34\,653 & 0\\
Full interpolation operators on fixed pairs & 5\,232 & 0\\
Rank defect tests on matrices from §11 & 2\,004 & 0\\
\bottomrule
\end{tabular}
\end{center}
For each fixed pair, let \(E\) evaluate monomials up to the first degree of saturation and let the columns of \(T\) be the interpolants of all point indicators in that basis. We checked \(ET=I\) and that \(TE\) raises no monomial degree. With a fixed tie rule the operator is linear. Thus for data \(y=Ef\) we have \(\deg Ty=\deg TEf\le\deg f\). This checks every possible assignment on that pair.

Rows of the table overlap and are not additive. The computational supplement contains the scripts, exact ranges, inputs and outputs.
\newpage
\begingroup\linespread{1.145}\selectfont\setlength{\parskip}{4.2pt}\pstart
\tit{15}{What a single degree detects}
Fix \(b,r\), with \(r\ge2\). Write \(T_*=2b-1\) and \(L_{r,n}(\lambda)=L_n(Z_r)\). Record the profile as a set of blocks with positions \(B(\lambda)=\{(s_i,\ell_i)\}\). For a block \((s,k)\) define the integer interval
\[
 I_r(s,k)=[2b-k,\ r(b-1)+k-(r-2)s]\cap\mathbb Z .
\]
\thm{10}{block visibility} Two spaces \(L_{r,n}\) agree if and only if they have the same set of blocks \((s,k)\) with \(n\in I_r(s,k)\) and, when \(n<T_*\), the same number
\[
 c_n=\min\{d,\max(0,n-b+1)\}.
\]
\prf Modulo \(L_{r,n}\), two distinct monomials have the same nonzero class precisely when they occur in the same sum (8). The supports are disjoint and each sum has unit coefficients after cancellation. Equality of classes is tested by membership of the difference in the given space.

For a block \((s,k)\) put \(a=b-s-k,\ h=b-s-1,\ w=2s+k\). In (8) we have \(0\le j_\nu\le h\), and the coordinates in \([a,h]\) give terms with exponents \(\bj+w\be_\nu\). A pair requires at least two such coordinates. The sum \(|\bj|+w\) takes all values from \(2a+w\) to \(rh+w\), since a sum of integer intervals has no gaps. This gives exactly \(I_r(s,k)\).

The exponent difference gives \(w\). The weights increase strictly. Among pairs of this weight the largest exponent in the raised coordinate is
\[
 E=w+\min(h,n-w-a)=b+s+k-1-\max(0,T_*-n).
\]
The second index must be at least \(a\). When the first reaches \(h\), the remaining sum lies in \([a,(r-1)h]\). Otherwise take the second index equal to \(a\) and all others zero. Hence \(u=E-b+1+\max(0,T_*-n)=s+k\), giving \(s=w-u,\ k=2u-w\).

For \(b\le n<T_*\) test \(z_1^{b+p}z_2^{n-b-p}\) with \(0\le p\le n-b\). For \(p\ge d\) the class is zero by (10). For \(p<d\) take the block with \(s\le p<s+k\). After subtracting \(w\) the first index is \(a+p-s\), and the second is at most \(h\). By (8) the class is nonzero. The number of such indices is \(c_n\).

Conversely, every interval contains \(T_*\). Below \(T_*\) we thus see all binomials in (10) of degree at most \(n\). Pure powers matter only if \(b+d\le n\), detected by \(c_n<n-b+1\), in which case \(d=c_n\). From \(T_*\) onwards an invisible block satisfies \(rh+w<n\) and supplies no term at all. The other blocks determine every sum (8), and (7) is common to all profiles.\eop
\par\endgroup
\newpage
\begingroup\linespread{1.145}\selectfont\setlength{\parskip}{4.2pt}\pstart
\tit{16}{Degrees that always determine the profile}
For distinct profiles of totals \(d,e\), put \(S=B(\lambda)\triangle B(\mu)\), and let \(C=b+\min(d,e)\) if \(d\ne e\) and \(C=+\infty\) otherwise.

\textit{Interval of distinction.} The spaces \(L_{r,n}\) differ precisely when
\[
 \min\bigl(C,2b-\max_{(s,k)\in S} k\bigr)
 \le n\le \max_{(s,k)\in S}\{r(b-1)+k-(r-2)s\}.
\]
Indeed, all intervals from \(S\) contain \(T_*\), and additional differences in \(c_n\) below \(T_*\) occupy exactly the possibly empty interval from \(C\) to \(T_*-1\).

At \(T_*-1\) we know the positions of all blocks of length at least two and the number \(\min(d,b-1)\). Gaps within this range must be ones. The sole ambiguity is whether to append a one to a profile of total \(b-1\). The extra block \((b-1,1)\) is visible only at \(T_*\) for every \(r\). It adds one constraint in (8) on the sum of coefficients of the pure powers \(z_\nu^{T_*}\). Thus if \(d\) is known, observing \(T_*-1\) suffices.

\thm{11}{complete classification of degrees} Write \(q=|K|\), including infinite fields in the case \(q>2b\). For fixed \(K,b,r\) the table lists all degrees in which the space of forms determines the profile for every pair in §1. In the last row \(D=\min(q-b,b-1)\).
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Condition & All sufficient degrees\\
\midrule
\(b=1\ \text{or}\ q\le b+1\)& \(n\ge0\)\\
\(b\ge2,\ q>2b\)& \(n=T_*\)\\
\(b=2,\ q=4\)& \(2\le n\le r+2\)\\
\(b+2\le q\le2b,\ q>4\)& \(T_*-1\le n\le T_*+(r-2)(b-D)\)\\
\bottomrule
\end{tabular}
\end{center}
\prf The first row admits at most one profile. For \(q>2b\), Lemma 12 gives all-ones profiles of lengths \(b-1,b\). Add one common node to the smaller pair. These same two pairs are indistinguishable in all other degrees and dimensions simultaneously.

For \(q<2b\) the axes intersect, while for \(q=2b\) disjoint axes have even drops by §17. Hence the block \((b-1,1)\) cannot occur. For \(q=4,\ b=2\) the only profiles are \((1),(2)\), giving the third row. In the last row \(s\le D-1\), so §15 makes all blocks visible from \(T_*\) through the stated upper endpoint. It is sharp. Compare all-ones profiles of lengths \(D-1,D\), padded with common nodes, since \(2D<q,\ b+D\le q\).

The lower endpoint follows by comparing \((2)\) and \((1,1)\) after adding \(b-2\) common nodes. The first comes from two disjoint pairs of equal sum, e.g. \(\{x,-x\},\{y,-y\}\) with \(xy\ne0,\ x\ne\pm y\) in odd characteristic or \(\{0,1\},\{x,x+1\}\) with \(x\ne0,1\) in characteristic two. Lemma~12 supplies the second profile over both types of fields.\eop
\par\endgroup
\newpage
\tit{17}{Two constructions in arbitrary characteristic}
\lem{12} If \(|K|>2d,\ d\ge1\), two disjoint axes of size \(d\) exist with every drop equal to one.

\prf Take \(t\in K^\times\) of order at least \(2d\). In a finite field choose a generator of the multiplicative group. In an infinite field avoid the roots of \(z^j-1\) for \(1\le j<2d\). Put
\[
 X=\{t^{-d},\ldots,t^{-1}\},\qquad Y=\{1,t,\ldots,t^{d-1}\},\qquad P=P_X,\quad Q=P_Y.
\]
A block \((s,k)\) with \(k\ge2\) would give \(SP\equiv R\pmod Q\) by (2), where \(\deg S=s,\ \deg R=d-s-k\). Cancelling factors gives
\[
 (z-t^{-1})P(tz)=t^d(z-t^{-d-1})P(z).
\]
Hence the polynomial
\[
 F(z)=(z-t^{-1})R(tz)S(z)-t^d(z-t^{-d-1})R(z)S(tz)
\]
vanishes at the first \(d-1\) nodes of \(Y\), since both \(z\) and \(tz\) belong to \(Y\). It also vanishes at zero. Its degree is at most \(d-k+1\le d-1\), so \(F=0\). Comparing coefficients of \(z^{d-k+1}\) gives \(t^{d-s-k}=t^{d+s}\). This is impossible since \(2\le2s+k\le2d-2\).\eop

\subt{17.1.\quad Reading the profile backwards}
For arbitrary disjoint axes of size \(d\) in \(\F_q\), put \(G=(z^q-z)/(PQ)\). The drops starting at \(Q,GQ'\bmod Q\) give the profile in reverse order.

\prf The last nonzero remainder \(R_\tau\) is constant. Taking one more step in (2) gives \(Q\mid S_{\tau+1}P\) and \(\deg S_{\tau+1}=d\). Hence \(S_{\tau+1}\) is a nonzero scalar multiple of \(Q\). Differentiating \(PQG=z^q-z\) gives \(PGQ'\equiv-1\pmod Q\). By (2), \(S_\tau\) is proportional to \(GQ'\bmod Q\). The identities \(S_{i+1}=-D_iS_i+S_{i-1}\) are Euclidean divisions in reverse order. Scalar factors preserve degrees.\eop

\textit{When the axes exhaust the field.} If \(q=2d,\ d\ge2\), then \(G=1\), the characteristic is two and \(d\) is even. Squaring is bijective on the field, so there is a unique decomposition
\[
 Q=A^2+zB^2,\qquad \deg A=d/2>\deg B,\qquad Q'=B^2\ne0 .
\]
The first drop from the end is \(2(\deg A-\deg B)\). Next \(Q\bmod B^2=(A\bmod B)^2\), and all further divisions are squares of the divisions for \(A,B\). Thus the reversed profile consists of the doubled drops for \(A,B\). In particular all drops are even, as required in the proof of Theorem 11.
\newpage
\begingroup\linespread{1.145}\selectfont\setlength{\parskip}{4.2pt}\pstart
\tit{18}{Reconstruction from ranks alone}
\thm{13}{three rank functions} For fixed \(b\), the polynomials \(h_2,h_3,h_4\) from §7 determine the ordered profile over every field. The ranks in all degrees suffice without knowing the kernels of evaluation.

\prf For an integer \(q\ge-1\) define the Laurent polynomial with integer coefficients
\[
 P_q(x)=\sum_{(s,k)\in B(\lambda)}\left(x^{qs-k}-x^{q(s+k)+k}\right).
\]
Here \(q\) is a parameter and \(P_q\) is unrelated to the node polynomial. Expanding (12) gives
\[
 (1-T)^rh_r(T)=(1-T^b)^r+
 \sum_{j=1}^r(-1)^j\binom rj T^{jb}P_{j-2}(T^{-1}).
\]
We know \(d\) from \(h_2(1)=2b^2-(b-d)^2\) and \(P_{-1}(x)=x^{-d}-1\) by telescoping. For \(r=2,3,4\) we successively obtain \(P_0,P_1,P_2\) since the last multiplier is a signed monomial.

\subt{18.1.\quad Recovering intervals from their overlap}
We show that any \(P_q\) with \(q\ge2\) determines the blocks by itself. Put \(\alpha=1+2/q\). The intervals \(I=[s,s+k)\) partition \(U=[0,d)\), where \(d=-P_q'(1)/(q+2)\). Expand each \(I\) about its centre \(c\) by the factor \(\alpha\), obtaining \(I^*=[s-k/q,s+k+k/q)\). Summing the coefficients of \(P_q\) through exponent \(\lfloor qy\rfloor\) gives the coverage function
\[
 C(y)=\sum_I{\bf1}_{I^*}(y),\qquad
 \int_U C(t)\,dt < \int_{\mathbb R} C(t)\,dt =\alpha|U|\le2|U| .
\]
Strict inequality holds for a nonempty family since the first interval extends to the left of \(U\). On \(U\) we have \(C\ge1\). Hence some interior point \(y\) away from endpoints has \(C(y)=1\). It suffices to inspect the midpoints of the cells of \(\frac1q\mathbb Z\).

Put \(G=C-\alpha{\bf1}_U,\ z=y-c\), where \(c\) is the centre of the unique interval containing \(y\). In the integrals below every other interval contributes zero. It and its expansion lie on one side of \(y\), and on the left their mass and first moment cancel. Integrating over the remaining interval gives
\[
 \int_{-\infty}^y G(t)\,dt=-(\alpha-1)z,\qquad
 \int_{-\infty}^y(y-t)G(t)\,dt=\frac{\alpha-1}2\left(\frac{\alpha k^2}4-z^2\right).
\]
This recovers \(z\), the positive length \(k\) and the start \(s=y-z-k/2\). Remove \(I\) from \(U\), subtract \({\bf1}_{I^*}\) from \(C\) and repeat. The argument still applies to sets with gaps. Interval calculations use rational numbers regardless of the characteristic of \(K\). Taking \(q=2\) proves the theorem.\eop
\par\endgroup
\newpage
\begingroup\linespread{1.145}\selectfont\setlength{\parskip}{4.2pt}\pstart
\tit{19}{Dimensions three and four suffice}
\textit{Strengthening of Theorem 13.} For fixed \(b\), the polynomial \(G=(1-T)h_4-4h_3\) already determines the ordered profile.

\prf The value \(G(1)=-4(2b^3-(b-d)^3)\) gives \(d\). Reflect the intervals from §18 by putting \(a=b-s-k\). Set \(Q_j(T)=T^{jb}P_j(T^{-1})\). Then
\[
 \begin{aligned}
 Q_j(T)&=\sum_{(s,k)}(T^{j(a+k)+k}-T^{ja-k}),\\
 (1-T)^3G&=(1-T^b)^4-4(1-T^b)^3+8T^b(T^d-1)+T^{2b}(Q_2-6Q_0).
 \end{aligned}
\]
In particular \(Q_1\) cancels. Put \(U=[b-d,b)\), and let \(C\) count coverings by \([a-k/2,a+3k/2)\). Taking the negative sum of coefficients of \(Q_2-6Q_0\) through exponent \(\lfloor2y\rfloor\) gives, for \(2y\notin\mathbb Z\), the function
\[
 W(y)=C(y)-6\#\{(s,k):k>2|y|\}.
\]
Suppose two profiles give the same \(W\). Remove all common blocks from both, updating \(W,U,C\) on each side. If length multiplicities agree, the two functions \(C\) coincide and §18 finishes the proof. Otherwise let \(2u\) be the largest length whose multiplicities differ.

For \(y>u\) the functions \(C\) agree away from endpoints. Within the remaining \(U\) above \(u\) there can be no interval where \(C=1\). Integrating from the right as in §18 after reflection would recover a common block. Thus \(C-2{\bf1}_U\) is nonnegative almost everywhere there and outside \(U\). Its integral on the line is zero, and on \([0,u]\) it is at least \(-1\). Since \(U\subset[0,b)\), both profiles satisfy
\[
 \int_{-\infty}^0 C(t)\,dt\le u.
\]
A jump of \(C\) at \(-u\) counts intervals starting there, since all right endpoints are positive. Each covers \((-u,0)\), so the jump is zero or one. Yet equality of \(W\) forces the jumps to differ by a nonzero multiple of six. This is impossible.\eop

Among ranges \(2,\ldots,R\) the least \(R\) sufficient uniformly over fields and sizes is four. The following example over \(\F_{19}\) was found during an AI-assisted check of an earlier draft.
\begin{center}
\begin{tabular}{@{}llc@{\qquad}rr@{}}
\toprule
\(X\)&\(Y\)&\(\lambda\)&\(\dim E_{\le10}\ (r=4)\)&\(D_4\)\\
\midrule
\(\{0,5,9,10,15,16\}\)&\(\{4,8,12,13,14,18\}\)&\((1,3,2)\)&968&21\\
\(\{1,2,3,6,11,18\}\)&\(\{4,8,9,10,13,16\}\)&\((2,3,1)\)&969&22\\
\bottomrule
\end{tabular}
\end{center}
The two profiles share \(d,P_0\) and \(P_1=x^{-1}+x^{-2}-x^7-x^8\). Section 18 gives equality of \(h_2,h_3\) in all degrees. Direct evaluation in dimension four detects the first difference in degree 10. By §6.1 and adjoining common nodes these same profiles occur for every \(b\ge6\) over \(\mathbb R\) and algebraically closed fields.
\par\endgroup
\newpage
\begingroup\linespread{1.08}\selectfont\setlength{\parskip}{4.2pt}\pstart
\tit{20}{When one rank function suffices}
\thm{14}{sufficient condition} Let \(p=2m+1\ge5\) be prime and set \(q=p-2,\ M_j=((q+1)^j-1)/q\). The polynomial \(h_p\) alone, for fixed \(b\), determines the profile if
\[
 d<1+M_{m+1}+q M_m .
\]
\prf The identity \(h_p(1)=2b^p-(b-d)^p\) gives \(d\). Reduce the identity in §18 modulo \(p\) over the integers. Terms with \(1\le j<p\) vanish, so we know \(P_q\) modulo \(p\). We recover \(C\) exactly by showing that for \(y\notin\frac1q\mathbb Z\) the excess \(C(y)-{\bf1}_{[0,d)}(y)\) is less than \(p\).

Otherwise choose \(p\) intervals reaching \(y\) only after expansion. On one side let \(\delta\) be the distance to the nearest chosen interval. If the preceding intervals occupy length \(S\), the next must have length at least \(qS+A\), where \(A=\lceil q\delta\rceil\ge1\). The recurrence \(S\mapsto(q+1)S+A\) for \(n\) intervals gives a total of at least \(AM_n\).

For two sides write \(n\ge l>0,\ n+l=p\), with constants \(A,B\). An interval of length at least one lies between the groups. The distances sum to at least one and neither argument of the ceiling is integral. Thus \(A+B\ge q+1\), whence
\[
 d\ge1+AM_n+BM_l\ge1+M_n+qM_l\ge1+M_{m+1}+qM_m .
\]
The last step follows from the increase \((q+1)^n-q(q+1)^{l-1}>1\) on moving one interval from the smaller group to the larger. Thus the one-sided bound \(M_p\) also suffices. This contradiction and §18 finish the proof.\eop

This gives \(d\le36\) for \(p=5\) and \(d\le474\) for \(p=7\). In the test in §25, \(h_4\) alone separated all profiles with \(d\le17\). This paper leaves the general case of \(h_4\) open.

\subt{20.1.\quad Choosing one dimension for a given size}
A single dimension \(p=O(\log b/\log\log b)\) suffices for all profiles at a given sufficiently large \(b\). Indeed, the right side in Theorem 14 exceeds \((p-1)^{(p-1)/2}\). For \(N=\lceil3\log b/\log\log b\rceil\) and \(p>N\), the logarithm of the latter expression is at least
\[
 \tfrac12 N\log N=(\tfrac32+o(1))\log b .
\]
For large \(N\) a prime lies between \(N\) and \(3N\). For completeness let \(V_n\) denote the product of the primes up to \(n\). Then
\[
 \frac{2^n}{(n+1)n^{\sqrt n}}\le V_n\le 4^n.
\]
For the lower bound use \(\binom n{\lfloor n/2\rfloor}\ge2^n/(n+1)\). In the exponent of a prime \(u\) in this coefficient each power \(u^j\le n\) contributes zero or one when counting multiples in the factorials. Only \(u\le\sqrt n\) can occur more than once, and the product of all copies of a given \(u\) is at most \(n\). This gives the factor \(n^{\sqrt n}\).

The upper bound follows by induction from \(V_1=1\). For \(n=2a\) we have \(V_{2a}\le V_a\binom{2a}a\). For \(n=2a+1\ge3\) we have \(V_{2a+1}\le V_{a+1}\binom{2a+1}a\), and the equal central terms give \(\binom{2a+1}a\le2^{2a}\). Together the estimates give \(V_{3N}>V_N\) for large \(N\). This proves the claimed sufficient order of growth.
\par\endgroup
\newpage
\begingroup\linespread{1.145}\selectfont\setlength{\parskip}{4.2pt}\pstart
\tit{21}{Two variables per generator for arbitrary axes}
Return to \(Z=A\cup B\) from §2 and write \(I(Z)\) for its vanishing ideal. For each block on axis \(i\) write \(a=m_i-s-k\) and \(w=M_i-m_i+2s+k\). The low interval \([a,a+k)\) corresponds to the high interval \([a+w,a+w+k)\).

\thm{15}{universal Gröbner basis} The same list is a Gröbner basis of \(I(Z)\) for every monomial order. Take the polynomials
\[
 \operatorname{lcm}(P_{A_i},P_{B_i})(z_i),\qquad
 P_{A_i}(z_i)P_{B_j}(z_j)\quad(i\ne j),
\]
and for \(i<j\) and each pair of blocks with low starts \(a,c\) and weights \(w,v\), possibly unequal,
\[
 \frac{V_{i,a}(z_i) F_{j,c}(z_j)}{\eta_i(a)}
 -
 \frac{F_{i,a}(z_i) V_{j,c}(z_j)}{\eta_j(c)} .
\]
Their top-degree forms are a universal Gröbner basis of \(J(Z)\).

\prf The first two families vanish on \(Z\). In the last family both terms have values \((0,F_{i,a}F_{j,c})\). In any order the leading monomials share a factor \(z_i^az_j^c\). It remains to compare \(z_i^w\) and \(z_j^v\).

The first family bounds the exponents strictly below \(M_i+m_i-g_i\). When all are below \(M_i\), only indices in \(I_A\cup I_B\) remain. Outside both boxes, the thresholds for the two sides are met or exceeded on distinct axes, so the second family applies.

If the exponent on \(i\) reaches \(M_i\), all others must be below \(m_j\), again by the second family. Lowering the high exponent by its block weight gives \(\bj\in C\setminus C_0\). Among possible lifts of this index only the one with the smallest power \(z_i^{w_i(j_i)}\) in the given order among finite shifts can remain. Every larger lift is divisible by the leading monomial from the third family for these two blocks.

At most \(|I_A\cup I_B|+|C|-|C_0|=|Z|\) monomials remain. Evaluation on \(Z\) is surjective by interpolation on the full product of coordinate sets. The remainders therefore span a space of dimension \(|Z|\). All listed monomials are standard and every polynomial in the ideal reduces to zero.

For \(J\), first compare total degrees and use the given order to break ties. Apply the proof to \(I\). Every form in \(J_n\) lifts with its leading monomial preserved for this refined order. Comparisons on homogeneous forms have not changed.\eop

\textit{Corollary.} For \(R=K[\bz]\) and the projection \(Z_F\) onto axes \(F\), every order, restricted to the indicated variables on the right, satisfies
\[
 \operatorname{in} I(Z)=\sum_{1\le |F|\le2}R\,\operatorname{in} I(Z_F).
\]
The same holds for \(J\), and also with \(\operatorname{in}\) omitted. Each generator already vanishes on the relevant projection or is the leading form of such a polynomial.
\par\endgroup
\newpage
\begingroup\linespread{1.145}\selectfont\setlength{\parskip}{4.2pt}\pstart
\tit{22}{How many nodes erase a weight}
For two axes \(X,Y\) of arbitrary sizes as in §2 let \(\kappa(w)\) be the length of the block of weight \(w\), set to zero for absent weights. If either axis is empty the profile is empty. Tildes denote another pair of axes.

\thm{16}{stability and exact cost} We have
\[
 \max_w|\kappa(w)-\tilde\kappa(w)|
 \le E=\sum_{x\in K}|{\bf1}_X(x)-{\bf1}_Y(x)-{\bf1}_{\tilde X}(x)+{\bf1}_{\tilde Y}(x)|.
\]
The fewest individual node deletions from the axes needed to erase weight \(w\) is exactly \(\kappa(w)\).

\prf Write \(P=P_X,\ Q=P_Y\), temporarily using \(M=\deg P,\ m=\deg Q\) in that order. By (2) each block gives an identity with \(S,T\ne0\)
\[
 SP-TQ=R\ne0,\quad \gcd(S,T)=1,\quad
 k=m-\deg S-\deg R>0,\quad w=M+\deg S-\deg R .
\]
Coprimality follows from the unit determinant of consecutive multiplier pairs in the Euclidean algorithm. Since \(M+\deg S=m+\deg T\), this description is symmetric under interchange of sides.

Conversely every such identity comes from a block. Arrange \(M\ge m\). Then \(\deg S<m-g\) since \(\gcd(P,Q)\mid R\). Choose \(s_i\le\deg S<s_i+\ell_i\). Now \(RS_i-R_iS\) is divisible by \(Q\) and has degree below \(m\). It vanishes, so the multiplier pairs differ by a nonzero scalar.

Reduce \(A/B=\tilde P Q/(P\tilde Q)\) to lowest terms. Then \(E=\deg A+\deg B\) since node polynomials have simple roots. In the identity
\[
 (SB)\tilde P-(TA)\tilde Q=(B\tilde P/P)R
\]
divide by \(\gcd(SB,TA)\) of degree \(e\). Comparing degrees gives the same weight and length \(k-E+2e\) whenever positive. Thus \(\tilde\kappa(w)\ge k-E\). Interchanging the pairs proves the bound.

A deletion costs one. In \(X\) at least \(M-\deg T=m-\deg S\ge k\) nodes lie outside the zeros of \(T\). Delete \(k\) of them with node polynomial \(B\). The multipliers \(SB,T\) remain coprime and the computed length is zero. A surviving block of this weight would have strictly smaller degrees for both its first multiplier and its remainder. The same determinant argument would make the two multiplier pairs proportional, which is impossible since their degrees differ.\eop

For \(t\) replacements in §1, \(E\le2t\). The right endpoint in §15 is \(r(b-1)+w-rs\). At fixed weight \(s\) changes by at most \(t\), and disappearing blocks have \(k\le2t\). By (13), \(|D_r-\tilde D_r|\le rt\). Take \(P=z^b-1,\ Q=z^b-2\) over \(\mathbb C\), \(b\ge(r+1)t,\ t\ge1\), and replace \(t\) nodes of \(X\) with new nodes outside both axes. Then \(e=0\) and \((0,b)\) becomes \((t,b-2t)\). Length \(t\) remains on either side, so (13) gives a decrease of exactly \(rt\).
\par\endgroup
\newpage
\begingroup\linespread{1.145}\selectfont\setlength{\parskip}{4.2pt}\pstart
\tit{23}{Comparison with earlier results}
\subt{23.1.\quad The vanishing ideal and its bases}
Lemma 6.1 of [1] gives generators from the first two families in §21 after redundant products are removed. Generation of \(I(Z)\) by projections onto at most two axes already follows. The additional step in Theorem 15 concerns simultaneous control of all orders. For each pair of blocks we add a polynomial whose leading monomial depends on a comparison of two powers. This gives equality for initial ideals even when the standard monomials change with the order.

For \(J\) one must distinguish projection from intersection with a subring. Take \(A=\{0,1\}\times\{0\}\) and \(B=\{2,3\}\times\{1\}\) over \(\mathbb Q\). The polynomial \(x(x-1)(x-2)-6y(x-2)\) vanishes on the two grids. Thus \(x^3\in J(Z)\), while the projection onto the first axis requires degree four.

\subt{23.2.\quad Full rank and size of the defect}
For the sizes of §11 the factorisation of De Marchi and Usevich [11, §4] leads to univariate determinants. For a set \(Z\) of \(m\) nodes, \(g=P_Z\) and the other node polynomial \(f\), a typical factor is
\[
 \det\operatorname{ev}_Z(1,z,\ldots,z^{k-1},f,zf,\ldots,z^{m-k-1}f).
\]
For \(0<k<\min(m,\deg f)\), division by the Vandermonde determinant gives up to sign the principal subresultant coefficient of index \(k\) [18, §2, (4)]. A classical criterion detects the remainder degrees [19, Thm. 3.2]. This yields the full-rank criterion. We also obtain the exact count~(18) and the bounds~(19).

\subt{23.3.\quad Two disjoint complete intersections}
For \(r=2,\ d=b\) the projective closures are disjoint complete intersections of type \((b,b)\). The homogenising variable is nonzero at every point, so reduction by it gives the series \(h_2\). Under the hypotheses of [20, Prop. 2.1], with \(\pi_i\) as in that paper, multiplying the series from their formula (3) by \((1-T)^2\) gives
\[
 1-T^{2b}+\sum_i(T^{3b-\pi_i}-T^{b+\pi_i}).
\]
Comparing coefficients of \(T^{2b+j}\) for \(j>0\) with (14) gives
\[
 \#\{i:\ell_i=j\}=\#\{i:\pi_i=b-j\}-\#\{i:\pi_i=b+j\}.
\]
The identity compares multiplicities after cancellation. It does not identify lists of generator degrees. Section 19 uses higher dimensions to recover the ordering.
\par\endgroup
\newpage
\tit{24}{References}
\begingroup\small\raggedright\setlength{\parskip}{4pt}\pstart
\bibitemtext{1}{E. Aichinger, N. Hauser, \href{https://arxiv.org/abs/2612.36666}{\emph{Finite Point Sets with Invariant Gröbner Staircases}}, arXiv:2612.36666 (2026), §6, Lemma 6.1 and Theorem 6.2.}
\bibitemtext{2}{N. Alon, \href{https://doi.org/10.1017/S0963548398003411}{\emph{Combinatorial Nullstellensatz}}, Combinatorics, Probability and Computing \textbf{8} (1999), 7--29. \href{https://web.math.princeton.edu/~nalon/PDFS/null2.pdf}{Theorem 1.1}.}
\bibitemtext{3}{N. Altafi, A. Iarrobino, L. Khatami, \href{https://doi.org/10.1016/j.jalgebra.2020.04.015}{\emph{Complete intersection Jordan types in height two}}, Journal of Algebra \textbf{557} (2020), 224--277. \href{https://arxiv.org/abs/1810.00716}{arXiv:1810.00716}, §2, Corollaries 2.16 and 2.18.}
\bibitemtext{4}{P. Borwein, P. Lisoněk, C. Percival, \href{https://doi.org/10.1090/S0025-5718-02-01504-1}{\emph{Computational investigations of the Prouhet--Tarry--Escott problem}}, Mathematics of Computation \textbf{72} (2003), 2063--2070. \href{https://www.daemonology.net/papers/pte.pdf}{Lemma 1}.}
\bibitemtext{5}{P. Bubenik, N. Milićević, \href{https://doi.org/10.1007/s10208-020-09482-9}{\emph{Homological algebra for persistence modules}}, Foundations of Computational Mathematics \textbf{21} (2021), 1233--1278. \href{https://arxiv.org/abs/1905.05744}{arXiv:1905.05744}, Proposition 1.1.}
\bibitemtext{6}{G. M. Díaz-Toca, N. Ben Atti, \href{https://doi.org/10.1080/00207160802322340}{\emph{Block LU factorization of Hankel and Bezout matrices and Euclidean algorithm}}, International Journal of Computer Mathematics \textbf{86} (2009), 135--149.}
\bibitemtext{7}{A. Dukes, A. Ferraguti, G. Micheli, \href{https://doi.org/10.1007/s10623-022-01046-y}{\emph{Optimal selection for good polynomials of degree up to five}}, Designs, Codes and Cryptography \textbf{90} (2022), 1427--1436. \href{https://arxiv.org/abs/2104.01434}{arXiv:2104.01434}, §1.}
\bibitemtext{8}{G.-N. Han, \href{https://doi.org/10.1016/j.aim.2016.08.013}{\emph{Hankel continued fraction and its applications}}, Advances in Mathematics \textbf{303} (2016), 295--321. \href{https://arxiv.org/pdf/1406.1593v1}{arXiv:1406.1593v1}, Lemma 2.2, (2.5).}
\bibitemtext{9}{M. S. Floater, \href{https://doi.org/10.1016/j.jat.2017.06.002}{\emph{Polynomial interpolation on interlacing rectangular grids}}, Journal of Approximation Theory \textbf{222} (2017), 64--73.}
\bibitemtext{10}{H. H. López, C. Rentería-Márquez, R. H. Villarreal, \href{https://doi.org/10.1007/s10623-012-9714-2}{\emph{Affine Cartesian codes}}, Designs, Codes and Cryptography \textbf{71} (2014), 5--19. \href{https://arxiv.org/abs/1202.0085}{arXiv:1202.0085}, §2.}
\bibitemtext{11}{S. De Marchi, K. Usevich, \href{https://doi.org/10.1016/j.laa.2014.01.034}{\emph{On certain multivariate Vandermonde determinants whose variables separate}}, Linear Algebra and its Applications \textbf{449} (2014), 17--27. \href{https://arxiv.org/abs/1311.6455}{arXiv:1311.6455}, §4.}
\bibitemtext{12}{I. Tamo, A. Barg, \href{https://doi.org/10.1109/TIT.2014.2321280}{\emph{A family of optimal locally recoverable codes}}, IEEE Transactions on Information Theory \textbf{60} (2014), 4661--4676. \href{https://arxiv.org/abs/1311.3284}{arXiv:1311.3284}, Proposition 3.4.}
\bibitemtext{13}{E. D. Davis, A. V. Geramita, F. Orecchia, \href{https://doi.org/10.1090/S0002-9939-1985-0776185-6}{\emph{Gorenstein algebras and the Cayley--Bacharach theorem}}, Proceedings of the American Mathematical Society \textbf{93} (1985), 593--597, Theorem 3.}
\bibitemtext{14}{J.-B. Bost, H. Chen, \href{https://arxiv.org/abs/1203.0216}{\emph{Concerning the semistability of tensor products in Arakelov geometry}}, arXiv:1203.0216 (2012), §5.1.}
\bibitemtext{15}{The Stacks Project Authors, \emph{The Stacks Project}, \href{https://stacks.math.columbia.edu/tag/0C4J}{Tag 0C4J}, Lemma 29.4.6.}
\bibitemtext{16}{M. Gasca, T. Sauer, \href{https://doi.org/10.1023/A:1018981505752}{\emph{Polynomial interpolation in several variables}}, Advances in Computational Mathematics \textbf{12} (2000), 377--410. \href{https://pcmap.unizar.es/~gasca/investig/GSSurvey.pdf}{Theorem 3.2 and Definition 3.3}.}
\bibitemtext{17}{N. Dyn, M. S. Floater, \href{https://doi.org/10.1016/j.jat.2013.09.008}{\emph{Multivariate polynomial interpolation on lower sets}}, Journal of Approximation Theory \textbf{177} (2014), 34--42, §§3--4.}
\bibitemtext{18}{C. D’Andrea, T. Krick, A. Szanto, \href{https://doi.org/10.1016/j.jalgebra.2005.08.016}{\emph{Multivariate subresultants in roots}}, Journal of Algebra \textbf{302} (2006), 16--36. \href{https://arxiv.org/abs/math/0501281}{arXiv:math/0501281}, §2, equation (4).}
\bibitemtext{19}{D. S. Arnon, G. E. Collins, S. McCallum, \href{https://doi.org/10.1137/0213054}{\emph{Cylindrical algebraic decomposition I: The basic algorithm}}, SIAM Journal on Computing \textbf{13} (1984), 865--877. \href{https://docs.lib.purdue.edu/cstech/351/}{Purdue Technical Report 82-427} (1982), Theorem 3.2.}
\bibitemtext{20}{A. Ragusa, G. Zappalà, \href{https://doi.org/10.1216/JCA-2017-9-3-423}{\emph{A structure theorem for most unions of complete intersections}}, Journal of Commutative Algebra \textbf{9} (2017), 423--439. \href{https://arxiv.org/abs/1210.4003}{arXiv:1210.4003}, Theorem 1.4, Remark 1.5 and Proposition 2.1.}
\endgroup
\newpage
\begingroup\linespread{1.04}\selectfont\setlength{\parskip}{3.4pt}\pstart
\tit{25}{Verification, provenance and open questions}
\subt{25.1.\quad Attempts to falsify the results}
The additional checks concern §§15--22. In the first test elimination on nodes determines relations among columns. In the second we generate them from (10) without nodes. We compare entire spaces in a given degree.
\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Scope & Count\\
\midrule
Grid pairs tested on nodes & 22\,513\\
Evaluation matrix columns & 2\,976\,255\\
Fixed-degree comparisons using generators & 553\,725\\
Normalised disjoint pairs, \(q\le16\) & 645\,616\\
Abstract profiles with total from 1 to 17 & 131\,071\\
Reconstructions from \(G\) and \(b\) in §19 & 6\,141\\
Configurations tested under different monomial orders & 154\\
Single replacements on the first axis & 232\,680\\
Minimum deletion counts checked & 16\,470\\
\bottomrule
\end{tabular}
\end{center}
There were zero discrepancies in the checks listed. The ranges overlap. The deletion check covered every ordered pair of subsets of fields with 2, 3, 5 and 7 elements. For each weight, a recurrence over all single deletions computed the minimum number of steps. A separate check covered 61\,680 choices of nodes prescribed by the proof.

\subt{25.2.\quad Limits of the conclusions}
It remains open here whether for every \(b\) the function \(h_4\) alone determines the profile. Realisability of prescribed profiles over a fixed field is also unresolved in general. Theorem 11 concerns separation of realisable profiles, whereas Theorem 7 concerns uniqueness of a grid for a prescribed form.

\subt{25.3.\quad Materials and author contribution}
The supplement to version 0.3 includes sources, Python and C++17 programs, inputs, outputs, checksums and replay instructions. The general proofs are independent of these programs. The table in §12 forms part of the computational argument for \(\F_{37}\).

An AI-assisted check of an earlier draft supplied the example over \(\F_{19}\), the scaling test in §10 and pointers for the comparisons in §23. It also independently identified the exceptional role of degree \(2b-1\) in two variables over \(\mathbb R\) and algebraically closed fields.

Sławomir Dubiel formulated the research questions and directed the investigation and its verification. OpenAI tools, including Astra, assisted with the mathematical arguments, implementation, literature review and internal attempts at falsification. Computations were run locally. This preprint has not been peer reviewed.\par
\par\endgroup
\end{document}